\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\usepackage{booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\newcommand{\holeat}[1]{%
  \draw[thick] (#1-0.6,2.06) .. controls (#1-0.25,1.72) and (#1+0.25,1.72) .. (#1+0.6,2.06);
  \draw[thick] (#1-0.45,1.9) .. controls (#1-0.15,2.12) and (#1+0.15,2.12) .. (#1+0.45,1.9);}
\newcommand{\outlinepath}{(2,0) -- (12,0) arc (-90:90:2) -- (2,4) arc (90:270:2) -- cycle}
\newcommand{\surfacebase}{%
  \draw[thick] \outlinepath;
  \holeat{2}\holeat{5}\holeat{8}\holeat{11}
  \draw[thick,fill=white] (12.9,2) ellipse (0.18 and 0.55);}
\newcommand{\bridgecurve}[2]{%
  \draw[#2] (#1+0.55,2.0) .. controls (#1+1.2,1.6) and (#1+1.8,1.6) .. (#1+2.45,2.0);
  \draw[#2,dashed] (#1+0.55,2.0) .. controls (#1+1.2,2.4) and (#1+1.8,2.4) .. (#1+2.45,2.0);}
\newcommand{\holecurve}[2]{\draw[#2] (#1,1.95) ellipse (1.0 and 0.7);}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{maintheorem}{Theorem A}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\Q}{\mathbf{Q}}
\newcommand{\Z}{\mathbf{Z}}
\newcommand{\F}{\mathbf{F}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\Aff}{\mathrm{Aff}}
\newcommand{\Mod}{\operatorname{Mod}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Inn}{\operatorname{Inn}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\Iv}{\mathrm{I}}
\newcommand{\PW}{\mathrm{PW}}

\title[A counterexample to Ivanov's conjecture in genus four]{A counterexample to Ivanov's conjecture in genus four}
\author{Wenchang Yang}

\begin{document}

\begin{abstract}
Let $\Sigma_4$ be a closed orientable surface of genus four. We construct a
normal subgroup $N$ of finite index in the mapping class group $\Mod(\Sigma_4)$
with $\dim_\Q H_1(N;\Q)\ge 162$. This disproves Ivanov's conjecture that
finite-index subgroups of mapping class groups of closed surfaces of genus at
least three have finite abelianization. The subgroup $N$ is the kernel of the
linear part of an affine representation of $\Mod(\Sigma_4)$ on
$\Q(\zeta_3)^{81}$ with finite linear image. It is obtained by adding a handle
to Fu's Heisenberg cocycle in genus three, and it descends from the surface
with one boundary component to the closed surface because $3$ divides $g-1$.
\end{abstract}

\maketitle

\section{Introduction}

Let $\Sigma_{g,n}$ be a connected closed orientable surface of genus $g$ with
$n$ punctures, and $\Mod(\Sigma_{g,n})$ its mapping class group. Ivanov asked
whether every finite-index subgroup of $\Mod(\Sigma_{g,n})$ has finite
abelianization when $g\ge 3$ \cite{IvanovProblems}; see also
\cite{FarbProblems}. We write $\Iv_{g,n}$ for this assertion. It fails for
$g\le 2$ \cite{McCarthy,Taherkhani}, and it holds for every finite-index subgroup
containing the Torelli group, in particular for all congruence subgroups
\cite{Hain,PutmanCongruence}.

Putman and Wieland \cite{PW} related $\Iv_{g,n}$ to finiteness of orbits of the
mapping class group on the homology of finite covers. Writing $\PW_{g,n}$ for
their conjecture, they proved
\[
 \PW_{g-1,n+1}\Longrightarrow\Iv_{g,n},\qquad
 \Iv_{g,n+1}\Longrightarrow\PW_{g,n}\qquad(g\ge 3).
\]
Markovi\'c disproved $\PW_{2,0}$ \cite{Markovic}, and Landesman and Litt proved
strong positive results for representations of small rank
\cite{LLCanonical,LLPW}. Recently Fu \cite{Fu} constructed a finite Heisenberg
representation of the closed genus-three surface group together with a nonzero
cocycle whose class is fixed by a finite-index subgroup of $\Mod_{3,1}$. This
disproves $\PW_{3,0}$ and, through \cite{PW}, the marked-point assertion
$\Iv_{3,1}$; Fu makes no assertion about the unmarked group $\Mod(\Sigma_3)$
\cite[\S1.1]{Fu}. Our main result concerns the closed surface of genus four.

\begin{maintheorem}
Let $G=\Mod(\Sigma_4)$ be the mapping class group of the closed oriented surface
of genus four. There is a normal subgroup $N\lhd G$ with
\[
 [G:N]=3^9\,|\Sp_8(\F_3)|=3^{25}\prod_{j=1}^4(3^{2j}-1)
 \qquad\text{and}\qquad
 \dim_\Q H_1(N;\Q)\ge 162 .
\]
In particular $N$ surjects onto $\Z$, and $\Iv_{4,0}$ is false.
\end{maintheorem}

\begin{corollary}\label{cor:consequences}
\begin{enumerate}
\item For every $n\ge 0$, $\Mod(\Sigma_{4,n})$ has a finite-index subgroup with
infinite abelianization; so does the mapping class group of a genus-four surface
with one boundary component.
\item $\Mod(\Sigma_4)$ and $\Mod(\Sigma_{4,n})$ do not have Kazhdan's property~(T).
\item The Putman--Wieland conjecture $\PW_{3,1}$ fails.
\item The moduli stack $\mathcal M_4$ has a finite \'etale cover $\widetilde{\mathcal M}_4$
with $\dim H^1(\widetilde{\mathcal M}_4;\Q)\ge 162$.
\item Let $D_3\lhd G$ be the normal closure of the cubes of all Dehn twists about
nonseparating curves. Then $D_3\subset N$; hence $G/D_3$ is infinite and has a
finite-index subgroup with infinite abelianization.
\end{enumerate}
\end{corollary}

A negative answer to the property~(T) question for all genera was announced by
Andersen \cite{Andersen} using quantum representations. Concerning (5), Funar
proved that $\Mod(\Sigma_g)/\langle\!\langle T^k\rangle\!\rangle$ is infinite for
$g\ge 3$ and $k\notin\{1,2,3,4,6,8,12\}$ \cite{Funar}.

The subgroup $N$ is the kernel of the linear part of an affine representation
\[
 (R,b)\colon G\longrightarrow \Aff(V),\qquad V=\Q(\zeta)^{81},
 \quad \zeta^2+\zeta+1=0,
\]
given on the nine Humphries generators by Table~\ref{tab:generators}. The
construction has three stages.

First, Fu's representation $\rho$ of $\pi_1(\Sigma_3)$ and cocycle $z$ define an
affine representation of $\pi_1(\Sigma_3)$ with trivial affine centralizer. Every
Lickorish generator of $\Mod_{3,1}$ preserves its affine conjugacy class, so
uniqueness of intertwiners yields a homomorphism
$\Psi\colon\Mod(\Sigma_3^\partial)\to\Aff(\Q(\zeta)^{27})$
(Theorem~\ref{thm:genus3}). The coefficient representation, the cocycle and the
twist identities are due to Fu \cite[\S\S2--3, Appendix~A]{Fu}; we recall the
computations we need.

Second, we tensor with a fixed vector on a fourth factor and add the two remaining
Humphries generators. By Wajnryb's presentation of $\Mod(\Sigma_4^\partial)$, the
only new relations are a few Artin relations, which are checked directly
(Proposition~\ref{prop:extension}).

Third, we show that the disk-pushing subgroup
$P=\ker(\Mod(\Sigma_4^\partial)\to\Mod(\Sigma_4))$ acts trivially
(Proposition~\ref{prop:descent}). This happens in three steps. The linear part of
every element of $P$ is a scalar, because the conjugation action of $P$ on the
Heisenberg group is governed by the first Johnson homomorphism modulo $3$, and the
symplectic contraction of $\tau(p)=[p]\wedge\omega$ is $(g-1)[p]=3[p]$. The scalar is
trivial, because it is a class function factoring through the boundary twist, and
the affine action has no fixed point. Finally the translation part vanishes on $P$,
since it factors through $H_1(\Sigma_4;\Q)$, whose coinvariants under a finite-index
subgroup of $\Mod(\Sigma_4)$ are zero.

That the translation does not vanish on $\ker R$ is seen on a point push supported in
a genus-three subsurface (Lemma~\ref{lem:witness}). Both the extension and the descent
are special to genus four (Remark~\ref{rem:genus5} and the remark following
Proposition~\ref{prop:descent}); the cases $\Iv_{3,0}$ and $\Iv_{g,0}$, $g\ge5$, remain
open.

\section{Preliminaries}\label{sec:affine}

\subsection{Affine representations}
Let $F$ be a field of characteristic zero and $V$ a finite-dimensional
$F$-vector space. An affine map is a pair $(L,a)$, $L\in\GL(V)$, $a\in V$, acting
by $y\mapsto Ly+a$; composition is $(L,a)(L',a')=(LL',a+La')$. A homomorphism
$(R,b)\colon\Gamma\to\Aff(V)$ is a representation $R$ together with a cocycle
$b\in Z^1(\Gamma;V)$, i.e.\ $b(gh)=b(g)+R(g)b(h)$.

\begin{lemma}\label{lem:affine}
Let $\Gamma$ be finitely generated and $(R,b)\colon\Gamma\to\Aff(V)$ a
homomorphism with $R(\Gamma)$ finite. Put $N=\ker R$. Then $N$ has finite index,
$b|_N\colon N\to V$ is a homomorphism satisfying $b(gng^{-1})=R(g)b(n)$, and
$\dim_\Q H_1(N;\Q)\ge\dim_\Q\operatorname{span}_\Q b(N)$. If $b|_N\neq0$, then $N$
surjects onto $\Z$.
\end{lemma}

\begin{proof}
On $N$ the cocycle identity reads $b(nn')=b(n)+b(n')$. For $g\in\Gamma$, $n\in N$,
\[
b(gng^{-1})=b(g)+R(g)b(n)+R(g)b(g^{-1})=R(g)b(n),
\]
since $0=b(gg^{-1})=b(g)+R(g)b(g^{-1})$. The image $b(N)$ is a finitely generated
subgroup of the torsion-free abelian group $(V,+)$, hence free abelian of rank
$\dim_\Q\operatorname{span}_\Q b(N)$, and $b|_N$ factors through $H_1(N;\Z)$. If this
rank is positive, $b(N)$ surjects onto $\Z$.
\end{proof}

\subsection{Heisenberg groups}
Throughout, $\zeta$ is a primitive cube root of unity, $F=\Q(\zeta)$, and indices
of basis vectors are read in $\F_3$. Let $U=F^3$ with basis $e_0,e_1,e_2$ and put
\begin{equation}\label{eq:onefactor}
\begin{gathered}
Ae_x=e_{x+1},\qquad Be_x=\zeta^{-x}e_x,\qquad De_x=\zeta^{x^2-x}e_x,\\
Q=\frac{I+\zeta^2A+A^2}{1-\zeta},\qquad
Q^{-1}=\frac{I+A+\zeta A^2}{1-\zeta^2},\qquad u=e_0-\zeta e_1 .
\end{gathered}
\end{equation}
Then $A^3=B^3=I$ and $ABA^{-1}B^{-1}=\zeta I$; the formula for $Q^{-1}$ follows from
$(1-\zeta)(1-\zeta^2)=3$. On $V_g=U^{\otimes g}$, with basis indexed by
$x\in\F_3^g$, write $A_i,B_i,D_i,Q_i$ for the operators on the $i$th factor and,
for $1\le k<g$,
\begin{equation}\label{eq:bridge}
M_ke_x=\zeta^{(x_k-x_{k+1})(x_k-x_{k+1}+1)}e_x .
\end{equation}
The group $\cH_g=\langle A_i,B_i\rangle\subset\GL(V_g)$ has order $3^{2g+1}$, centre
$\langle\zeta I\rangle$, and $\cH_g/\langle\zeta I\rangle\cong\F_3^{2g}$ with the
commutator pairing as standard symplectic form. Its representation on $V_g$ is
absolutely irreducible: the joint eigenspaces of the $B_i$ are the basis lines, and the
$A_i$ permute them transitively.

\begin{lemma}\label{lem:identities}
On one tensor factor,
\begin{equation}\label{eq:handle}
DAD^{-1}=AB,\quad DBD^{-1}=B,\quad QAQ^{-1}=A,\quad QBQ^{-1}=BA,\quad Du=Qu=u .
\end{equation}
On factors $k,k+1$ write $A,B$ and $C,L$ for the shifts and clocks, $M=M_k$, and
$T=\zeta^2L^{-1}B$. Then $T=CL^{-1}C^{-1}B$ and
\begin{equation}\label{eq:bridgeid}
MAM^{-1}=AT,\qquad MBM^{-1}=T^{-1}BT=B,\qquad MCM^{-1}=T^{-1}C,\qquad MLM^{-1}=L .
\end{equation}
If $g\ge2$, each of $D_i,Q_i,M_k$ has determinant one on $V_g$.
\end{lemma}

\begin{proof}
For $D$ and $M$ compare ratios of consecutive diagonal entries. For $D$ the ratio is
$\zeta^{(x+1)^2-(x+1)-x^2+x}=\zeta^{2x}=\zeta^{-x}$. For $M$ it is
$\zeta^{-1-x_k+x_{k+1}}$ in the $A$-direction and $\zeta^{x_k-x_{k+1}}$ in the
$C$-direction, which are the coefficients of $AT$ and $T^{-1}C$. For $Q$ put
$p(X)=1+\zeta^2X+X^2$; then $p(A)B=Bp(\zeta A)$, $p(\zeta A)=Ap(A)$ modulo $A^3-I$, and
$p(A)u=(1-\zeta)u$. Also $CL^{-1}C^{-1}e_y=\zeta^{y-1}e_y$, which gives
$T=CL^{-1}C^{-1}B$. The operator $D$ has eigenvalues $1,1,\zeta^2$ on $U$, the circulant
$Q$ has eigenvalues $1,1,\zeta$, and $M_k$ has eigenvalue $\zeta^2$ on one third of the
basis of $V_g$ and $1$ on the rest. In each case the nontrivial eigenvalue has
multiplicity $3^{g-1}$, which is divisible by $3$ when $g\ge2$.
\end{proof}

\subsection{Surface conventions}
Let $\Sigma_g^\partial$ be a compact surface of genus $g$ with one boundary
component and a base point $*\in\partial\Sigma_g^\partial$. Fix a free basis
$a_1,b_1,\dots,a_g,b_g$ of $\pi_1(\Sigma_g^\partial,*)=F_{2g}$ with boundary word
$\prod_i[a_i,b_i]$, where $[x,y]=xyx^{-1}y^{-1}$. The group $\Mod(\Sigma_g^\partial)$ of
isotopy classes rel boundary acts faithfully on $F_{2g}$ \cite[Chapter~8]{FM}.
Following Cousin and Heu \cite[\S6, Lemma~6.2.1 and Table~3]{CH} and Fu
\cite[\S3.1]{Fu}, the right-handed Lickorish twists $d_i,q_i$ $(1\le i\le g)$ and
$m_k$ $(1\le k<g)$ act by
\begin{equation}\label{eq:lickorish}
\begin{aligned}
d_i\colon&\ a_i\mapsto a_ib_i,\\
q_i\colon&\ b_i\mapsto b_ia_i^{-1},\\
m_k\colon&\ a_k\mapsto a_k\Theta_k,\quad b_k\mapsto\Theta_k^{-1}b_k\Theta_k,\quad
a_{k+1}\mapsto\Theta_k^{-1}a_{k+1},\qquad
\Theta_k=a_{k+1}b_{k+1}^{-1}a_{k+1}^{-1}b_k,
\end{aligned}
\end{equation}
fixing all other generators. (Fu writes $\nu_i=q_i^{-1}$.) Each of these
automorphisms fixes the boundary word. The twists $d_i$ and $q_i$ are supported in
the $i$th handle, and $m_k$ in the union of the handles $k$ and $k+1$.

\section{The genus-three affine representation}\label{sec:genus3}

Let $\pi=\pi_1(\Sigma_3,*)$ be the closed genus-three surface group, generated by the
images of $a_i,b_i$. Put $V_3=U^{\otimes3}$, $v_3=u^{\otimes3}$, and
\[
\rho\colon\pi\to\GL(V_3),\qquad \rho(a_i)=A_i,\ \rho(b_i)=B_i,
\]
which is well defined since the surface relator maps to $\zeta^3I=I$. Following
Fu, fix $(\lambda_1,\lambda_2,\lambda_3)=(1,-\zeta^2,0)$ and define
\begin{equation}\label{eq:cocycle}
z(a_i)=\lambda_i(A_i-I)v_3,\qquad z(b_i)=\lambda_i(B_i-I)v_3 .
\end{equation}

\begin{lemma}[Fu]\label{lem:cocycle}
The formulas \eqref{eq:cocycle} define a cocycle $z\in Z^1(\pi;V_3)$ with nonzero
class. The affine representation $(\rho,z)\colon\pi\to\Aff(V_3)$ has trivial
centralizer in $\Aff(V_3)$.
\end{lemma}

\begin{proof}
On $\langle a_i,b_i\rangle$ the cocycle is the coboundary of $\lambda_iv_3$, so
$z([a_i,b_i])=(\zeta-1)\lambda_iv_3$, and on the relator
$z\bigl(\prod[a_i,b_i]\bigr)=(\zeta-1)(\lambda_1+\zeta\lambda_2+\zeta^2\lambda_3)v_3=0$.
If $z=\delta w$, vanishing on $a_3,b_3$ forces $A_3w=B_3w=w$, hence $\zeta w=w$ and
$w=0$, contradicting $z(a_1)\neq0$.

Let $(sI,t)$ centralize $(\rho,z)$; its linear part is scalar by Schur's lemma.
Comparing translations of $(sI,t)(\rho(x),z(x))$ and $(\rho(x),z(x))(sI,t)$ gives
$(s-1)z(x)=(\rho(x)-I)t$ for all $x$. If $s\neq1$ then $[z]=0$; so $s=1$, $t$ is
$\pi$-invariant, and $t=0$ by irreducibility.
\end{proof}

For $\sigma\in\Aut(\pi)$, an \emph{affine intertwiner} of $\sigma$ is
$\Phi\in\Aff(V_3)$ with
\begin{equation}\label{eq:intertwiner}
\Phi\,(\rho,z)(x)\,\Phi^{-1}=(\rho,z)(\sigma x)\qquad(x\in\pi).
\end{equation}
By Lemma~\ref{lem:cocycle} it is unique if it exists. The automorphisms admitting an
intertwiner form a subgroup, on which $\sigma\mapsto\Phi_\sigma$ is a homomorphism.

\begin{proposition}[Fu]\label{prop:twists}
Regard the twists \eqref{eq:lickorish} for $g=3$ as automorphisms of $\pi$. Their
affine intertwiners exist and are
\[
\Phi_{d_i}=(D_i,0),\qquad \Phi_{q_i}=(Q_i^{-1},0),\qquad \Phi_{m_1}=(M_1,0),
\]
\[
\Phi_{m_2}=(M_2,s),\qquad s=(M_2-I)v_3=(\zeta-1)\,u\otimes e_1\otimes e_0 .
\]
\end{proposition}

\begin{proof}
For $\Phi=(P,a)$, condition \eqref{eq:intertwiner} amounts to
$P\rho(x)P^{-1}=\rho(\sigma x)$ together with
\begin{equation}\label{eq:transl}
z(\sigma x)=Pz(x)-(\rho(\sigma x)-I)a ,
\end{equation}
and it suffices to check both on the six generators. Equivalently, writing the
cocycle on each handle as the coboundary of a potential, conjugation by $(P,a)$
replaces a potential $c$ by $Pc-a$. The linear identities are
Lemma~\ref{lem:identities}, with $T=\rho(\Theta_k)$ for $m_k$. For $d_i$ and $q_i$ the
operators $D$ and $Q^{\pm1}$ fix $u$, hence every potential $\lambda_jv_3$, and
\eqref{eq:transl} holds with $a=0$.

Consider a bridge $m_k$, let $j$ be the remaining handle, and write
$(\lambda,\mu,\nu)=(\lambda_k,\lambda_{k+1},\lambda_j)$. The relation
$\lambda_1+\zeta\lambda_2+\zeta^2\lambda_3=0$ and its cyclic rotations give
\begin{equation}\label{eq:scalars}
\mu-\lambda=\zeta(\lambda-\nu),\qquad \mu-\nu=-\zeta^2(\lambda-\nu).
\end{equation}
On factors $k,k+1$ put $s_2=u\otimes u$ and
\[
f=(M-I)s_2=(\zeta-1)\,e_1\otimes e_0,\qquad
t_2=(\zeta^2L^{-1}-I)s_2=(\zeta^2-1)\,u\otimes e_0 ,
\]
tensored with $u$ in factor $j$. Then
$T^{-1}t_2=(\zeta^2-1)(\zeta e_0-e_1)\otimes e_0$ and
$\zeta T^{-1}t_2-f=(\zeta-\zeta^2)\,e_0\otimes e_0$, while
\[
\begin{aligned}
(AT-I)f&=(\zeta-1)(\zeta e_2-e_1)\otimes e_0=\zeta At_2,\\
(T^{-1}C-I)f&=(\zeta-1)\,e_1\otimes(\zeta e_1-e_0)=-\zeta^2(I-B^{-1})s_2,
\end{aligned}
\]
and $(L-I)f=0$, $(B-I)(\zeta T^{-1}t_2-f)=0$. Evaluating the cocycle on $\Theta_k$
gives $z(\Theta_k)=\lambda(T-I)v_3+(\mu-\lambda)t_2$. Put
$p_1=\lambda v_3+(\lambda-\nu)f$ and $p_2=\mu v_3+(\mu-\nu)f$. Using \eqref{eq:scalars},
\[
\begin{aligned}
z(a_k\Theta_k)&=(AT-I)\lambda v_3+(\mu-\lambda)At_2=(AT-I)p_1,\\
z(\Theta_k^{-1}b_k\Theta_k)&=(B-I)\bigl(\lambda v_3+(\mu-\lambda)T^{-1}t_2\bigr)=(B-I)p_1,\\
z(\Theta_k^{-1}a_{k+1})&=(T^{-1}C-I)\mu v_3+(\mu-\lambda)(I-B^{-1})v_3=(T^{-1}C-I)p_2,\\
z(b_{k+1})&=(L-I)\mu v_3=(L-I)p_2 .
\end{aligned}
\]
Thus the cocycle $z\circ m_k$ has potentials $p_1,p_2$ on the handles $k,k+1$ and
$\nu v_3$ on the handle $j$. Since $Mv_3=v_3+f$, these are $Mc-a$ for the old potentials
$c$ and $a=\nu f=\nu(M_k-I)v_3$. For $k=1$ the remaining handle has $\nu=\lambda_3=0$;
for $k=2$ it has $\nu=\lambda_1=1$.
\end{proof}

\begin{theorem}\label{thm:genus3}
Capping $\Sigma_3^\partial$ with a once-marked disk gives
$\Mod(\Sigma_3^\partial)\to\Mod_{3,1}\hookrightarrow\Aut(\pi)$. There is a unique
homomorphism
\[
\Psi\colon\Mod(\Sigma_3^\partial)\longrightarrow\Aff(V_3)
\]
such that $\Psi(f)$ is the affine intertwiner of the image of $f$ in $\Aut(\pi)$. Its
linear part has finite image, which normalizes $\cH_3$.
\end{theorem}

\begin{proof}
The Lickorish twists generate $\Mod(\Sigma_3^\partial)$ (\cite[Chapter~4]{FM},
\cite[\S3.1]{Fu}), and each admits an intertwiner by Proposition~\ref{prop:twists}.
Hence every element of the image of $\Mod(\Sigma_3^\partial)$ in $\Aut(\pi)$ admits a
unique intertwiner, and uniqueness makes the assignment multiplicative. The linear
parts normalize $\cH_3=\rho(\pi)\cdot\langle\zeta I\rangle$. The kernel of the
conjugation map to the finite group $\Aut(\cH_3)$ consists of scalars, which have
determinant one by Lemma~\ref{lem:identities} and therefore lie in
$\mu_{27}\cap F^\times=\mu_3$.
\end{proof}

\begin{remark}\label{rem:fu}
The point-pushing subgroup of $\Mod_{3,1}$ is $\Inn(\pi)\cong\pi$, and the
intertwiner of conjugation by $\gamma$ is $(\rho,z)(\gamma)$ itself. For
$h=[a_1,a_2]$ we have $\rho(h)=I$, because $A_1$ and $A_2$ commute, and
$z(h)=(\lambda_2-\lambda_1)(A_1-I)(A_2-I)v_3\neq0$. By Lemma~\ref{lem:affine} this
recovers Fu's conclusion that $\Iv_{3,1}$ fails \cite{Fu}. The resulting character is
nonzero on point pushes, so it does not descend to $\Mod(\Sigma_3)$. The next two
sections show that after adding one handle a descent becomes possible.
\end{remark}

\section{Adding a fourth handle}\label{sec:extension}

From now on $V=V_4=U^{\otimes4}=V_3\otimes U$, $v=u^{\otimes4}$, and
\[
\iota\colon\Aff(V_3)\to\Aff(V),\qquad (L,a)\mapsto(L\otimes I_U,\ a\otimes u),
\]
an injective homomorphism. Set
\begin{equation}\label{eq:T}
\mathbf T=(M_2-I)v=(\zeta-1)\,u\otimes e_1\otimes e_0\otimes u .
\end{equation}

\begin{table}[ht]
\centering
\begin{tabular}{@{}cccc@{}}
\toprule
generator & mapping class & linear part & translation\\
\midrule
$t_0$ & $d_2$ & $D_2$ & $0$\\
$t_1$ & $d_1$ & $D_1$ & $0$\\
$t_2$ & $q_1$ & $Q_1^{-1}$ & $0$\\
$t_3$ & $m_1$ & $M_1$ & $0$\\
$t_4$ & $q_2$ & $Q_2^{-1}$ & $0$\\
$t_5$ & $m_2$ & $M_2$ & $\mathbf T$\\
$t_6$ & $q_3$ & $Q_3^{-1}$ & $0$\\
$t_7$ & $m_3$ & $M_3$ & $0$\\
$t_8$ & $q_4$ & $Q_4^{-1}$ & $0$\\
\bottomrule
\end{tabular}
\medskip
\caption{The affine maps assigned to the Humphries generators of $\Mod(\Sigma_4^\partial)$.}
\label{tab:generators}
\end{table}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.82,
  dcol/.style={very thick,green!45!black},
  qcol/.style={very thick,blue!70!black},
  mcol/.style={very thick,orange!85!black}]
  \begin{scope}
    \clip \outlinepath;
    \fill[black!7] (0,0) -- (9.5,0) .. controls (9.85,1.3) and (9.85,2.7) .. (9.5,4) -- (0,4) -- cycle;
  \end{scope}
  \surfacebase
  \draw[dcol] (0,2) .. controls (0.5,1.65) and (1.0,1.65) .. (1.42,2.0);
  \draw[dcol,dashed] (0,2) .. controls (0.5,2.35) and (1.0,2.35) .. (1.42,2.0);
  \draw[dcol] (5,1.81) .. controls (4.62,1.25) and (4.62,0.55) .. (5,0);
  \draw[dcol,dashed] (5,1.81) .. controls (5.38,1.25) and (5.38,0.55) .. (5,0);
  \holecurve{2}{qcol}\holecurve{5}{qcol}\holecurve{8}{qcol}\holecurve{11}{qcol}
  \bridgecurve{2}{mcol}\bridgecurve{5}{mcol}\bridgecurve{8}{mcol}
  \draw[thick,red!75!black] (9.5,4) .. controls (9.85,2.7) and (9.85,1.3) .. (9.5,0);
  \draw[thick,red!75!black,dashed] (9.5,4) .. controls (9.15,2.7) and (9.15,1.3) .. (9.5,0);
  \node[green!45!black] at (0.72,1.38) {\small $t_1$};
  \node[blue!70!black] at (2,2.95) {\small $t_2$};
  \node[orange!85!black] at (3.5,1.38) {\small $t_3$};
  \node[blue!70!black] at (5,2.95) {\small $t_4$};
  \node[orange!85!black] at (6.5,1.38) {\small $t_5$};
  \node[blue!70!black] at (8,2.95) {\small $t_6$};
  \node[orange!85!black] at (10.25,1.08) {\small $t_7$};
  \node[blue!70!black] at (11,2.95) {\small $t_8$};
  \node[green!45!black] at (4.42,0.75) {\small $t_0$};
  \node[red!75!black] at (9.6,4.35) {\small $\partial S$};
  \node at (13.4,2) {\small $\partial$};
  \node at (1.2,3.35) {$S$};
  \foreach \x/\n in {2/1,5/2,8/3,11/4} \node[black!60] at (\x,-0.35) {\scriptsize handle \n};
\end{tikzpicture}
\caption{The curves of the Humphries generators $t_0,\dots,t_8$ of
$\Mod(\Sigma_4^\partial)$ (schematic). Solid arcs lie on the front, dashed arcs on the
back. The twists $t_1=d_1$, $t_0=d_2$ are about meridians of the bars joining a hole
to the outer edge, $t_{2i}=q_i$ about the curve around the $i$th hole, and $t_{2k+1}=m_k$
about the meridian of the bar between the holes $k$ and $k+1$. The shaded subsurface
$S\cong\Sigma_3^\partial$ contains $c_0,\dots,c_6$; only $t_7$ and $t_8$ leave it.}
\label{fig:humphries}
\end{figure}

\begin{lemma}\label{lem:configuration}
Let $c_1,\dots,c_8$ be the curves of $t_1,\dots,t_8$ and $c_0$ that of $t_0$. Then
$c_i$ and $c_{i+1}$ meet once, $c_0$ meets $c_4$ once, and all other pairs are
disjoint. Up to an orientation-preserving homeomorphism of $\Sigma_4^\partial$,
$(c_0,\dots,c_8)$ is the configuration of Wajnryb's presentation
\cite[Theorem~1]{Wajnryb}.
\end{lemma}

\begin{proof}
These are the standard Lickorish curves of \cite[\S6]{CH}, drawn in
Figure~\ref{fig:humphries}, and the intersection
pattern can be read off there. It can also be obtained algebraically: distinct twists
$T_a,T_b$ commute if and only if $i(a,b)=0$ and satisfy the braid relation if and only
if $i(a,b)=1$ \cite[Chapter~3]{FM}, and the action \eqref{eq:lickorish} on $F_8$ is
faithful; a direct computation with \eqref{eq:lickorish} shows that $t_i,t_j$ satisfy
the braid relation for the edges $\{i,i+1\}$ and $\{0,4\}$ and commute otherwise.
Hence $c_1,\dots,c_8$ is an $8$-chain; its regular neighbourhood is
$\Sigma_4^\partial$ minus a collar and is unique up to homeomorphism.

The curve $c_0$ lies in the union $N_4$ of the handles $1$ and $2$, which is a regular
neighbourhood of $c_1\cup\dots\cup c_4$. It is disjoint from $c_1,c_2,c_3$ and
nonseparating. Since $N(c_1\cup c_2\cup c_3)\cong\Sigma_{1,2}$ and its complement in
$N_4$ is a pair of pants whose outer boundary separates, $c_0$ is isotopic to one of the
two boundary curves of $N(c_1\cup c_2\cup c_3)$, and Wajnryb's auxiliary curve is one of
these two. The hyperelliptic involution of the $8$-chain neighbourhood, the deck
transformation of its description as a double cover of a disk branched in nine points,
preserves every $c_i$ and exchanges these two boundary curves
(Figure~\ref{fig:involution}). It preserves
orientation and the boundary of $\Sigma_4^\partial$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.82]
  \begin{scope}
    \clip \outlinepath;
    \fill[black!7] (0,0) -- (5,0) .. controls (4.62,0.55) and (4.62,1.25) .. (5,1.81)
       -- (5,2.04) .. controls (4.62,2.6) and (4.62,3.4) .. (5,4) -- (0,4) -- cycle;
  \end{scope}
  \surfacebase
  \draw[very thick] (0,2) .. controls (0.5,1.65) and (1.0,1.65) .. (1.42,2.0);
  \draw[very thick,dashed] (0,2) .. controls (0.5,2.35) and (1.0,2.35) .. (1.42,2.0);
  \holecurve{2}{very thick}
  \bridgecurve{2}{very thick}
  \draw[very thick,red!75!black] (5,1.81) .. controls (4.62,1.25) and (4.62,0.55) .. (5,0);
  \draw[very thick,red!75!black,dashed] (5,1.81) .. controls (5.38,1.25) and (5.38,0.55) .. (5,0);
  \draw[very thick,red!75!black] (5,2.04) .. controls (4.62,2.6) and (4.62,3.4) .. (5,4);
  \draw[very thick,red!75!black,dashed] (5,2.04) .. controls (5.38,2.6) and (5.38,3.4) .. (5,4);
  \draw[dash dot,black!60] (-0.6,2) -- (14.6,2);
  \draw[-{Stealth[length=2.2mm]},black!60] (-0.35,2.45) arc (100:260:0.45);
  \node[black!60] at (-1.05,2) {$\iota$};
  \node at (0.72,1.38) {\small $c_1$};
  \node at (2,2.95) {\small $c_2$};
  \node at (3.5,1.38) {\small $c_3$};
  \node[red!75!black] at (4.42,0.75) {\small $c_0$};
  \node[red!75!black] at (4.42,3.25) {\small $c_0'$};
  \node at (13.4,2) {\small $\partial$};
\end{tikzpicture}
\caption{The regular neighbourhood of $c_1\cup c_2\cup c_3$ (shaded) is a torus with two
boundary curves $c_0$ and $c_0'$. The hyperelliptic involution $\iota$, rotation by $\pi$
about the horizontal axis, preserves each chain curve and exchanges $c_0$ and $c_0'$.}
\label{fig:involution}
\end{figure}

We use Wajnryb's theorem in the following form \cite[Theorem~1]{Wajnryb}, see also
\cite[\S5.2]{FM}: $\Mod(\Sigma_4^\partial)$ is generated by $t_0,\dots,t_8$ subject to
(A)~the Artin relations of the graph in Lemma~\ref{lem:configuration}; (B)~a
three-chain relation; and (C)~a lantern relation. The relations (B) and (C) are
words in $t_0,\dots,t_6$ only.

\begin{proposition}\label{prop:extension}
There is a unique homomorphism $(R,b)\colon\Mod(\Sigma_4^\partial)\to\Aff(V)$ taking
the values of Table~\ref{tab:generators}. Moreover
\begin{equation}\label{eq:equivariance}
R(f)\,\rho_4(x)\,R(f)^{-1}=\rho_4(f_*x)\qquad (f\in\Mod(\Sigma_4^\partial),\ x\in F_8),
\end{equation}
where $\rho_4\colon F_8\to\cH_4$ is given by $a_i\mapsto A_i$, $b_i\mapsto B_i$. In
particular $R$ has finite image.
\end{proposition}

\begin{proof}
Let $S\subset\Sigma_4^\partial$ be the union of the handles $1,2,3$ (shaded in
Figure~\ref{fig:humphries}), a subsurface
homeomorphic to $\Sigma_3^\partial$ that contains $c_0,\dots,c_6$. Extension by the
identity embeds $\Mod(S)$ in $\Mod(\Sigma_4^\partial)$. On $S$ the twists
$t_0,\dots,t_6$ are $d_2,d_1,q_1,m_1,q_2,m_2,q_3$, and by Proposition~\ref{prop:twists}
the elements $\iota\Psi(t_0),\dots,\iota\Psi(t_6)$ are the first seven rows of
Table~\ref{tab:generators}; note $\iota(M_2,s)=(M_2,\mathbf T)$. The relations of type
(A) among $t_0,\dots,t_6$, together with (B) and (C), hold in $\Mod(S)$: by
Lemma~\ref{lem:configuration} the curves $c_0,\dots,c_6$ form the genus-three
Humphries configuration in $S$, and these are Wajnryb's relations for
$\Mod(\Sigma_3^\partial)$. Since $\iota\Psi$ is a homomorphism on $\Mod(S)$, the table
satisfies them.

It remains to check the Artin relations involving $t_7=(M_3,0)$ and $t_8=(Q_4^{-1},0)$.
\begin{itemize}
\item $t_8$ commutes with $t_0,\dots,t_6$. Indeed $Q_4^{-1}$ acts on the fourth factor,
all other linear parts act on the first three, and $Q_4^{-1}\mathbf T=\mathbf T$
because $Q^{-1}u=u$.
\item $t_7$ commutes with $t_0,\dots,t_5$. The diagonal matrix $M_3$ commutes with the
diagonal matrices $D_1,D_2,M_1,M_2$ and with $Q_1^{-1},Q_2^{-1}$, which act on other
factors. The only translation condition is $(M_3-I)\mathbf T=0$. On the support of
$\mathbf T$ we have $x_3=0$ and $x_4\in\{0,1\}$, so $x_3-x_4\in\{0,2\}$, where
$(x_3-x_4)(x_3-x_4+1)\equiv0\pmod3$.
\item $t_6,t_7$ and $t_7,t_8$ satisfy the braid relation. The translations vanish.
Each of $Q_3^{-1},M_3,Q_4^{-1}$ has the form $I+\varepsilon p$ with
$\varepsilon=\zeta^2-1$ and $p$ an orthogonal projection for the standard Hermitian
form: for $M_3$ onto the span of the $e_x$ with $x_3-x_4=1$, for $Q_i^{-1}$ onto a
Fourier line in the $i$th factor. After fixing the remaining coordinates, the two
projections in each pair become rank-one projections $p,q$ with $pqp=p/3$ and
$qpq=q/3$, since a Fourier vector has coordinates of absolute value $3^{-1/2}$. Then
\[
(I+\varepsilon p)(I+\varepsilon q)(I+\varepsilon p)-(I+\varepsilon q)(I+\varepsilon p)(I+\varepsilon q)
=\varepsilon\Bigl(1+\varepsilon+\frac{\varepsilon^2}{3}\Bigr)(p-q)=0,
\]
because $1+\varepsilon+\varepsilon^2/3=\zeta^2+(\zeta-2\zeta^2+1)/3=0$.
\end{itemize}
Thus the table defines a homomorphism. Identity \eqref{eq:equivariance} holds on the
generators by Lemma~\ref{lem:identities}, applied to all four handles and all three
bridges, and both sides are multiplicative in $f$. Hence $R$ normalizes $\cH_4$, and
as in Theorem~\ref{thm:genus3} the kernel of the conjugation map
$R(\Mod(\Sigma_4^\partial))\to\Aut(\cH_4)$ consists of scalars of determinant one in
$F^\times$, that is, it lies in $\mu_3$.
\end{proof}

\begin{remark}\label{rem:genus5}
The same recipe does not extend to genus five. A further zero-translation generator
$M_4$ would have to commute with $t_5$, that is,
$(M_4-I)(M_2-I)u^{\otimes5}=0$; but on factors $4,5$ the vector
$(M-I)(u\otimes u)=(\zeta-1)e_1\otimes e_0$ is nonzero.
\end{remark}

\section{A nonzero period and the descent to the closed surface}\label{sec:descent}

\begin{lemma}\label{lem:witness}
Let $h=[a_1,a_2]\in\pi_1(\Sigma_3)$, and let $f\in\Mod(S)\subset\Mod(\Sigma_4^\partial)$ be a
lift of the point push of the capped surface along $h$. Then $R(f)=I$ and
\[
b(f)=\pm(\lambda_2-\lambda_1)(A_1-I)(A_2-I)v_3\otimes u\neq0 .
\]
\end{lemma}

\begin{proof}
By Theorem~\ref{thm:genus3} and Remark~\ref{rem:fu}, $\Psi(f)=(\rho,z)(h^{\pm1})$, the
sign depending on the convention for point pushes; this does not depend on the lift,
since $\Psi$ factors through $\Mod_{3,1}$. Now apply $\iota$.
\end{proof}

\begin{proposition}\label{prop:descent}
Let $P=\ker\bigl(\Mod(\Sigma_4^\partial)\to\Mod(\Sigma_4)\bigr)$. Then $R(P)=1$ and $b(P)=0$.
Hence $(R,b)$ descends to a homomorphism $\Mod(\Sigma_4)\to\Aff(V)$.
\end{proposition}

\begin{proof}
By the Birman exact sequence for the capping map (see \cite[Chapters~3--4]{FM}),
$P\cong\pi_1(UT\Sigma_4)$, the fibre generator maps to the boundary twist $T_\partial$,
and $P$ lies in the Torelli group $\cI_4^\partial$. For a simple loop $\gamma$, the push
of the boundary along $\gamma$ is the bounding pair map $T_{\gamma_+}T_{\gamma_-}^{-1}$,
where $\gamma_\pm$ cobound a pair of pants with $\partial$
(Figure~\ref{fig:push}; \cite[\S4.2]{FM}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.82]
  \fill[red!8,even odd rule] (11.85,2) ellipse (2.05 and 1.3) (11,1.95) ellipse (1.0 and 0.75);
  \surfacebase
  \draw[very thick,blue!70!black] (11,1.95) ellipse (1.0 and 0.75);
  \draw[very thick,blue!70!black] (11.85,2) ellipse (2.05 and 1.3);
  \node[blue!70!black] at (11,1.45) {\small $\gamma_-$};
  \node[blue!70!black] at (11.85,3.55) {\small $\gamma_+$};
  \node at (12.9,2.85) {\small $\partial$};
\end{tikzpicture}
\caption{Pushing the boundary component $\partial$ once around a simple loop $\gamma$ is
the bounding pair map $T_{\gamma_+}T_{\gamma_-}^{-1}$; the curves $\gamma_\pm$ and $\partial$
bound the shaded pair of pants.}
\label{fig:push}
\end{figure}

\emph{The linear part on $P$ is scalar.} Let $H=H_1(\Sigma_4;\Z)$ with intersection form
$\omega$, and let $\tau\colon\cI_4^\partial\to\Lambda^3H$ be the first Johnson
homomorphism. For $f\in\cI_4^\partial$ and $x\in F_8$, the element $f_*(x)x^{-1}$ lies in
$[F_8,F_8]$, and its class in $[F_8,F_8]/[F_8,[F_8,F_8]]\cong\Lambda^2H$ is $t_f([x])$,
where $t_f\colon H\to\Lambda^2H$ is the image of $\tau(f)$ under
$a\wedge b\wedge c\mapsto \omega(\cdot,a)\,b\wedge c+\omega(\cdot,b)\,c\wedge a+\omega(\cdot,c)\,a\wedge b$
\cite{Johnson}. The homomorphism $\rho_4$ kills $[F_8,[F_8,F_8]]$, and
$\rho_4([y,y'])=\zeta^{\epsilon\,\omega(y,y')}$ for a fixed sign $\epsilon$. Hence
\[
\rho_4(f_*x)=\rho_4(x)\,\zeta^{\epsilon\,\omega([x],\,C(\tau(f)))},\qquad
C(a\wedge b\wedge c)=\omega(b,c)a+\omega(c,a)b+\omega(a,b)c .
\]
For the disk-pushing subgroup, Johnson's formula gives $\tau(p)=\pm[p]\wedge\omega_0$
with $\omega_0=\sum_ia_i\wedge b_i$ \cite{Johnson}, \cite[\S2]{PutmanJohnson}, and
\[
C([p]\wedge\omega_0)=g[p]+\sum_i\bigl(\omega([p],a_i)b_i-\omega([p],b_i)a_i\bigr)=(g-1)[p]=3[p].
\]
Therefore $\rho_4\circ p_*=\rho_4$ for $p\in P$, and by \eqref{eq:equivariance} and
Schur's lemma $R(p)$ is a scalar, which lies in $\mu_3$ by
Proposition~\ref{prop:extension}.

\emph{The scalar is trivial.} The character $R|_P\colon P\to\mu_3$ is invariant under
conjugation by $\Mod(\Sigma_4^\partial)$, so it factors through the coinvariants of
$H_1(P;\Z)$. This group is an extension of $H$ by the cyclic subgroup generated by the
fibre class, which has order $2g-2=6$. The coinvariants of $H$ under the symplectic
action vanish: for a basis vector $a$ choose $y$ with $\omega(y,a)=1$, so that
$T_a(y)-y=\pm a$. Hence $R|_P$ is determined by $R(T_\partial)=\lambda I$. If
$\lambda\neq1$, the affine map $(R,b)(T_\partial)$ has a unique fixed point, which is fixed
by the whole group since $T_\partial$ is central; then $b$ vanishes on $\ker R$,
contradicting Lemma~\ref{lem:witness}. So $\lambda=1$ and $R(P)=1$.

\emph{The translation part vanishes on $P$.} Now $b|_P\colon P\to V$ is a homomorphism
with $b(gpg^{-1})=R(g)b(p)$ by Lemma~\ref{lem:affine}, and it factors through
$H_1(P;\Q)\cong H\otimes\Q$, the fibre class being torsion. For a basis vector $a$ of $H$,
represented by a nonseparating curve, choose $k\ge1$ with $R(T_a^k)=I$ and $y$ with
$\omega(y,a)=1$. Then $T_a^k(y)=y\pm ka$, and equivariance gives $b(y\pm ka)=b(y)$, so
$b(a)=0$. Hence $b|_P=0$.
\end{proof}

\begin{remark}
Genus four enters only in the first step. In genus $g$ the same computation shows that
an element $p$ of the disk-pushing subgroup acts on the Heisenberg quotient of $F_{2g}$ by
$x\mapsto x\,\zeta^{\pm(g-1)\omega(x,[p])}$, which is trivial exactly when $3\mid g-1$.
\end{remark}

\section{Proof of Theorem A}\label{sec:proof}

Let $(R,b)\colon G=\Mod(\Sigma_4)\to\Aff(V)$ be the homomorphism of
Proposition~\ref{prop:descent} and $N=\ker R$.

\emph{The order of $R(G)$.} By \eqref{eq:equivariance}, the conjugation action of $R(G)$
on $\cH_4/\langle\zeta I\rangle\cong H_1(\Sigma_4;\F_3)$ is the mod-$3$ symplectic action,
which maps onto $\Sp_8(\F_3)$. The linear parts of the point pushes in $S$ are
$\rho(\gamma)\otimes I$, $\gamma\in\pi_1(\Sigma_3)$, so $R(G)$ contains
$A_1,B_1,A_2,B_2,A_3,B_3$ and $\zeta I$. Since $\Sp_8(\F_3)$ is transitive on nonzero
vectors, conjugates of $A_1$ meet every nontrivial coset of $\langle\zeta I\rangle$ in
$\cH_4$; hence $\cH_4\subset R(G)$. An element of $R(G)$ acting trivially on
$\cH_4/\langle\zeta I\rangle$ induces on $\cH_4$ an automorphism of the form
$h\mapsto h\,\chi(\bar h)$ with $\chi\colon\F_3^8\to\langle\zeta\rangle$, which is inner
because the commutator pairing is nondegenerate. Such an element is therefore an
element of $\cH_4$ times a scalar, and the scalar lies in $\mu_3\subset\cH_4$. Thus
\[
1\to\cH_4\to R(G)\to\Sp_8(\F_3)\to1
\]
is exact, and $[G:N]=|R(G)|=3^9|\Sp_8(\F_3)|$.

\emph{The rank bound.} By Lemma~\ref{lem:witness}, $b(N)\neq0$. By Lemma~\ref{lem:affine}
the $\Q$-span $W$ of $b(N)$ is $R(G)$-invariant. Since $\zeta I\in R(G)$, $W$ is an
$F$-subspace, and it is $\cH_4$-invariant, so $W=V$ by absolute irreducibility. Hence
$\dim_\Q W=2\cdot81=162$, and Lemma~\ref{lem:affine} gives $\dim_\Q H_1(N;\Q)\ge162$ and a
surjection $N\to\Z$. \qed

\section{Consequences}\label{sec:consequences}

\begin{proof}[Proof of Corollary~\ref{cor:consequences}]
(1) The forgetful maps $\Mod(\Sigma_{4,n})\to\Mod(\Sigma_4)$ and
$\Mod(\Sigma_4^\partial)\to\Mod(\Sigma_4)$ are surjective, and the preimage of $N$ has
finite index and surjects onto $N$.

(2) Property~(T) passes to finite-index subgroups and to quotients, and it forces finite
abelianization.

(3) By \cite[Theorem~1.3]{PW}, in the form \cite[Theorem~1.5]{LLPW},
$\PW_{3,1}\Rightarrow\Iv_{4,0}$.

(4) The orbifold fundamental group of $\mathcal M_4$ is $\Mod(\Sigma_4)$, and its
universal cover, Teichm\"uller space, is contractible. The finite \'etale cover
corresponding to $N$ satisfies $H^1(\widetilde{\mathcal M}_4;\Q)=H^1(N;\Q)$.

(5) Every nonseparating twist is conjugate to $t_1$, and $(D_1,0)^3=(I,0)$. Hence $D_3$
lies in the kernel of $(R,b)$, the representation factors through $G/D_3$, and $N/D_3$
has a nonzero homomorphism to $\Q$.
\end{proof}

\begin{remark}
The subgroup $N$ does not contain the Torelli group: point pushes in $S$ along
nonseparating curves lie in $\cI_4$ but have linear parts $A_i,B_i\neq I$. In particular
$R$ does not factor through $\Sp_8(\Z)$, in accordance with \cite{Hain,PutmanCongruence}.
\end{remark}

\subsection*{Acknowledgements}
Generative AI was used in discovering the counterexample.

\end{document}